\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Conics over subfields of infinite degree},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Conics over subfields of infinite degree}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a computable totally real algebraic extension
in which the integral solubility of binary conics is undecidable
in every subfield of infinite degree.
At each stage a single number field supplies integral points
on a finite list of conics, while a prescribed splitting
condition excludes the other inputs.
The symmetric groups of the normal closures force each
subfield of infinite degree to contain infinitely many of these factors.
A ray class argument gives one sequence of quartics in three
variables that works even on arbitrary subrings whose fraction
field has infinite degree.
Within this field we also realize every Turing jump by passing
from one variable to two, even after finite extensions.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

How far can one pass down a tower of number fields without
losing an undecidable Diophantine problem?
We construct one field \(K\) for which the same sequence
of conics works in every subfield of infinite degree. At each finite
level conic solubility over the field is decidable.
Moreover one can list all elements of \(K\) of bounded
height. Thus even over the full field the corresponding
problem with one unknown is decidable.

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} proved undecidability over
\(\Z\) without a bound on the number of variables.
Sun and Xie~\cite{SX} report a five-integer bound and a
representation with three integers and one nonnegative
integer. We work over infinite algebraic extensions by a
separate method. The equations below give no decrease
in either bound over ordinary integers.

Shlapentokh~\cite{Shlap153} used elliptic curves retaining
finite generation to obtain undecidability in rings of
infinite algebraic extensions. The distinction between
univariate root sets and existential theories over
algebraic fields is also studied by
Ganz~\cite[Theorem~5.2]{Ganz153}. He describes the degree
pairs over general algebraic fields and obtains a computable
algebraic field with decidable root set and a complete problem
on systems of quadratics in three unknowns. Here a single
binary quadratic suffices. The same equations work on rings
of integers and persist under finite extensions up to a
finite prefix.
Our earlier construction with multiquadratic fields
assigned a separate quadratic extension to each successful
test. Removing that extension can destroy the corresponding
point. We arrange instead that every later factor carries
all earlier successes. The construction of simultaneous
points is related to Moret-Bailly's method of prescribing
local conditions \cite{Conrad153} and to Kadets's theorem
on symmetric specializations \cite{Kadets153}.
For the particular curves we use, we keep integral
coordinates and exhibit a prime with discriminant
exponent one.

\begin{definition}
Fix an effective algebraic closure of \(\Q\). A factor field
\(H_j\) is a selected root field of a totally real irreducible
polynomial of degree \(d_j\) with Galois group \(S_{d_j}\).
Our \(K\) is the compositum of a sequence of these fields.
Write \(\mathcal O_L\) for the algebraic integers of \(L\).
The effective Northcott property means that the elements of
absolute multiplicative Weil height at most \(B\) form a
computable finite list given the positive integer \(B\).
Subrings contain one. A computably enumerable set is the
set of values printed by a program allowed to run indefinitely.
\end{definition}

Figure~\ref{fig:fields153} gives the reason for repeating
positive instances in later factors. In the figure, \(F\)
is a number field and \([L:\Q]\) is infinite.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=large,row sep=large]
 & FK &\\
 K \arrow[ur,hook] & & L \arrow[ul,hook]\\
 & K\cap L \arrow[ul,hook] \arrow[ur,hook]&\\
 H_{j_1}\arrow[ur,hook] & H_{j_2}\arrow[u,hook] &
 H_{j_3}\arrow[ul,hook]
\end{tikzcd}
\caption{Infinitely many individual factors survive in \(L\).
The three shown here need not be consecutive. Each sufficiently
late one supplies a point on any fixed accepted conic.}
\label{fig:fields153}
\end{figure}

\begin{restated}{th:hereditary153}
Given an enumeration of any computably enumerable set
\(W\subseteq\Z_{>0}\), one can construct a totally real
infinite algebraic extension \(K/\Q\) with decidable membership
and computable lists of primes \(p_i,q_i,r_i,a_i,s_i\).
Put \(b_i=p_i q_i\). For every number field \(F\) the field
\(FK\) has the effective Northcott property, uniformly in \(F\).
Let \(L\) be any intermediate field of \(FK/\Q\)
of infinite degree over \(\Q\). For all \(i\) beyond a
computable bound depending only on \(F\), the following hold.
\begin{enumerate}
\item For every \(\mathcal O_{K\cap L}\subseteq R\subseteq L\),
\[
 i\in W\quad\Longleftrightarrow\quad
             x^2-r_i y^2=b_i\quad\text{for some }x,y\in R .
\]
When \(i\in W\) there are infinitely many integral points
already in each sufficiently late factor field contained in \(L\).
The same equivalence holds for the smooth hypersurfaces
\[
\begin{aligned}
 x^2-r_i y^2&=b_i(1-r_i z^2),\\
 x^2-r_i y^2&=b_i(1+p_i^2 D^2),\qquad
                     D=z^2\ \text{or}\ z^2-r_i w^2 .
\end{aligned}
\]
\item For every subring \(R\) of \(L\) with fraction field \(L\)
and each choice \(h=z^2-s_i\) or \(h=z^2-a_iw^2-s_i\),
\[
 i\in W\quad\Longleftrightarrow\quad
     x^2-r_i y^2=b_i h^2\quad\text{is soluble over }R.
\]
Every \(L\)-point is smooth, although the hypersurfaces have
geometric singularities. On affirmative inputs the points
over every such \(R\) are Zariski dense.
\end{enumerate}
All the displayed varieties are geometrically integral and
use every indicated variable. For \(F=\Q\) there are no
exceptional indices. These statements also cover every finite
extension of any subfield of \(K\) of infinite degree, by taking \(F\)
generated by the finitely many algebraic generators adjoined.
\end{restated}

For example, \(x^2-17y^2=35\) fails over \(\Q_5\) since
the valuation on the left is even. Example~\ref{ex:sim153}
gives an integral point over a totally real field of degree
ten. Scaling it by \(8^2-29=35\) reaches an order on which
the original conic still has no point, as shown in
Example~\ref{ex:order153}. In the general case we move a
single denominator to a prime where the required scaling
factor has a local zero.

We also prove the following distinction concerning uniformity.
\begin{restated}{th:bounds153}
For each unital subring \(R\subseteq FK\) with fraction field
of infinite degree over \(\Q\), solubility of single integer
quadratic equations with three unknowns is undecidable.
However, no computable sequence of single equations of degree
at most two, even with varying arity, has index set equal to
\(W\) up to finitely many changes on \emph{every} decidable
subring of \(K\) with fraction field \(K\), including \(K\)
itself.
\end{restated}

Theorem~\ref{th:jumps153} realizes the jump from any oracle
to its halting problem inside this one \(K\).
Theorem~\ref{th:spectrum153} also gives the least possible
degree in two variables once the univariate degree is fixed
among subfields of infinite degree in \(K\). For computably
enumerable degrees and degrees computing the halting problem
we determine all intermediate possibilities. The proof uses
two lists of conics. One persists in all the subfields, while
the other records which of the factors have been retained.

The reduction computes the coefficients from the input.
The primes used in these coefficients can be very large,
and we claim no complexity bound on finding them.

\section{Simultaneous integral points on binary quadrics}
\label{sec:sim153}

We want both coordinates of each of finitely many points to be
integral in a single totally real field. We obtain the second
coordinates by translating one algebraic integer \(t\). The first
coordinates are then integral over \(\mathbb Z[t]\). The main
issue is to make them belong to \(\mathbb Q(t)\) while retaining
control of its normal closure.

\begin{proposition}\label{prop:sim153}
Let \(b_i,r_i\) be positive integers for \(1\le i\le s\), with
\(s\ge0\). Let \(\Sigma\) be a finite set of primes such that
for every \(v\in\Sigma\) and every \(i\) there is a
\(y\in\mathbb Z_v\) with \(b_i+r_i y^2\) a nonzero square in
\(\mathbb Q_v\). Fix a finite Galois extension
\(M/\mathbb Q\), an integer \(m\ge5\) and an integer \(B>0\).
Put \(d:=m2^s\). One can effectively find a totally real field
\(H=\mathbb Q(t)\) of degree \(d\), integers \(c_i\), and
\(t,x_1,\ldots,x_s\in\mathcal O_H\) satisfying
\[
                 x_i^2=b_i+r_i(t-c_i)^2\qquad (1\le i\le s).
\]
Every prime of \(\Sigma\) splits completely in \(H\).
The normal closure of \(H\) has group \(S_d\) and is linearly
disjoint from \(M\). Some odd prime \(\ell>B\) splits completely
in \(M\) and occurs to exponent one in the discriminant of \(H\).
\end{proposition}

\begin{proof}
Choose distinct integers \(c_i\) so that each
\(b_i+r_i c_i^2\) is a nonzero square at all places in
\(\Sigma\). This follows by the Chinese remainder theorem since
nonzero squares form an open set in each local field. Put
\[
 h_i(T):=b_i+r_i(T-c_i)^2,\qquad
 C:\quad X_i^2=h_i(T)\quad(1\le i\le s).
\]
The two zeros of \(h_i\) are simple and have real part \(c_i\).
The zero sets are pairwise disjoint. Taking valuations at these
zeros shows that the square classes of the \(h_i\) are
independent over \(\overline{\mathbb Q}(T)\).
The coordinate ring is free over the polynomial ring in \(T\)
with basis \(X_I:=\prod_{i\in I}X_i\) for
\(I\subseteq\{1,\ldots,s\}\). After extension of constants to
\(\overline{\mathbb Q}\), localization at the generic point of the
line gives a field. Thus \(C\) is geometrically integral. It is
smooth by the Jacobian criterion, since at most one \(X_i\)
vanishes at any point and then \(h_i'(T)\ne0\).

\paragraph{A family of monic polynomials.}
Use independent parameters \(\mathbf a=(a_{u,I})\) and form
\[
 f_{\mathbf a}:=T^m+\sum_{u+|I|<m} a_{u,I}T^u X_I,\qquad
 P_{\mathbf a}(T):=\prod_{\epsilon\in\{1,-1\}^s}
             f_{\mathbf a}(T,\epsilon_1 X_1,\ldots,\epsilon_s X_s),
\]
where \(u\ge0\). The product is invariant under all sign changes,
so \(P_{\mathbf a}\in\mathbb Z[\mathbf a,T]\). Substituting
\(X_i^2=h_i(T)\) does not increase total degree in \(T,\mathbf X\).
Only the product of the leading terms reaches degree \(d\), so the
polynomial is monic. It is also the determinant of multiplication by
\(f_{\mathbf a}\) on the displayed free module. Hence the multiplicity
of a root \(t_0\) is the sum of the orders of vanishing of
\(f_{\mathbf a}\) at the points above \(t_0\). Indeed, over the
local ring of the line at \(t_0\) the valuation of this determinant
is the length of the cokernel, which is the sum of the local lengths
on the smooth curve over an algebraic closure.

Work over \(\overline{\mathbb Q}\) and write \(n\) for the
dimension of the parameter space. The variable terms span the
restrictions of all ambient polynomials of degree at most three,
by reduction of the squares. They can prescribe arbitrary jets
of total length at most four at distinct points. In fact a general
linear function separates the specified points and has nonzero
differential on the tangent line at each. Hermite interpolation
in this function suffices.

A double zero at a given point imposes two independent conditions.
Varying the point gives an incidence variety of dimension at most
\(n-1\). Two distinct zeros with the same \(T\)-coordinate also
impose two conditions, and the pairs vary in dimension at most
one because \(C\to\mathbb A^1\) is finite. Excluding the closures
of both images proves that the general polynomial has \(d\)
simple roots. Throughout the squarefree open set, each root comes
from a unique zero on \(C\).

\paragraph{The permutation group.}
The incidence variety of ordered pairs of distinct zeros is
irreducible. Over the complement of the diagonal in \(C\times C\)
it is an affine bundle of rank \(n-2\), by independence of the two
evaluations. Restricting to the nonempty squarefree open set thus
gives a transitive action on ordered pairs of distinct roots of the
generic polynomial. Indeed the components dominating the parameter
space correspond to the orbits on the geometric generic fibre.

Fix a geometric point \(P\) above \(T=0\). All \(X_i(P)\ne0\), so
\(T\) is a local parameter. Impose a double zero at \(P\). In this
affine subspace of codimension two a general section has exactly
that double zero, with all remaining zeros simple and all distinct
points of its zero set having distinct projections. A triple zero at
\(P\) costs one more condition. A double zero elsewhere, or a pair
of distinct further zeros above the same \(T\), costs two more
conditions with at most one moving parameter. A further zero above
\(0\) costs one condition with finitely many choices. The jet
calculation proves each count. Choose one such section over
\(\overline{\mathbb Q}\), with coefficients \(\mathbf a^0\).
Its polynomial has a double root at \(0\), and
\[
          \frac{\partial P_{\mathbf a}(0)}
               {\partial a_{0,\varnothing}}\bigg|_{\mathbf a^0}
                    \ne0,
\]
since exactly one factor over \(0\) vanishes. Varying just this
constant coefficient around a small complex circle interchanges
two roots and fixes all others. Indeed the simple roots vary
holomorphically and the remaining monic quadratic has discriminant
with a simple zero at the centre. This gives a transposition in
geometric monodromy. Double transitivity now gives \(S_d\), for
both the geometric and the arithmetic group.

\paragraph{Local conditions on the coefficients.}
By Hilbert irreducibility \cite[Chapter~3]{SerreSim153} there is
a rational specialization with group \(S_d\). By Chebotarev
choose two distinct primes outside \(\Sigma\), avoiding its
denominators and discriminant, where its squarefree factorization
types are \((d)\) and \((d-1,1)\), respectively. Fix the coefficient
residues of this specialization at these primes.

Choose an odd prime \(\ell>B\) outside these primes and \(\Sigma\)
splitting completely in a finite Galois extension containing \(M\)
and the entries of \(\mathbf a^0\). Avoid the finitely many bad
reductions of the double root construction. Thus, reducing at one
place over \(\ell\), the polynomial is \(T^2\) times a squarefree
polynomial prime to \(T\), and the displayed derivative is a unit.
Lift the parameters modulo \(\ell^2\), adjusting the constant
coefficient to make \(P_{\mathbf a}(0)\equiv\ell\bmod\ell^2\).
Hensel factorization then gives one quadratic reducing to \(T^2\)
and an unramified complementary factor. The quadratic is Eisenstein
and its discriminant has valuation one, since \(\ell\) is odd.
Thus inertia acts by a transposition. The discriminant of the
whole polynomial has valuation one, since the resultant of the
two factors is a unit.

For each \(v\in\Sigma\), take distinct \(t_1,\ldots,t_m\in
\mathbb Z_v\) sufficiently close to zero that all \(h_i(t_j)\)
are nonzero squares. The section \(\prod_j(T-t_j)\) has \(d\)
simple rational zeros on the curve over \(\mathbb Q_v\). At this
stage several zeros may project to the same \(T\). The implicit
function theorem on the curve preserves the \(d\) distinct local
points under small coefficient perturbations. Within that open
neighbourhood avoid the proper algebraic locus
\(\operatorname{disc}(P_{\mathbf a})=0\). The resulting polynomial
has \(d\) distinct roots over \(\mathbb Q_v\). This persists on a
residue class modulo a sufficiently high power of \(v\).

\paragraph{Real roots and integrality.}
Combine the finite congruences into one residue class for each
coefficient. For a large positive integer \(R\), start with
\(\prod_{j=1}^m(T-jR)\) and change each variable coefficient,
including the initially zero ones, by a bounded integer to meet
its class. The bound is independent of \(R\). On each of the
\(2^s\) real branches \(X_i=\pm\sqrt{h_i(T)}\), substitution of
\(T=Ru\) gives, uniformly on compact intervals,
\[
             R^{-m} f_{\mathbf a}
                  =\prod_{j=1}^m(u-j)+O(R^{-1}).
\]
Every term in the perturbation has total degree at most \(m-1\).
The sign changes on the intervals \([j-1/4,j+1/4]\) give at least
\(m\) distinct points on each branch. The squarefree reduction
at the first auxiliary prime ensures that all these points have
distinct projections. Hence all \(d\) roots are real.

The two factorization types give a transitive group containing
a \((d-1)\)-cycle, hence a doubly transitive group. Together with
inertia at \(\ell\) this gives \(S_d\). The intersection of the
splitting field with \(M\) is Galois and unramified at \(\ell\).
Its fixing subgroup contains the transposition and consequently
all its conjugates, so the intersection is \(\mathbb Q\).
For any root \(t\) put \(H:=\mathbb Q(t)\). The discriminant
valuation one at \(\ell\) passes to the field discriminant by the
index formula. The unique zero of \(f_{\mathbf a}\) above \(t\)
is fixed by the absolute Galois group of \(H\). Thus all \(x_i\)
belong to \(H\), and they are integral since \(t\) is integral
and their defining equations are monic.

For effectivity one can enumerate integral shifts and coefficient
tuples together with the three auxiliary primes. Check the
factorization types, the double root reduction and valuation of
the constant term at \(\ell\), splitting of \(\ell\) in \(M\),
complete local splitting at \(\Sigma\), and the real root count.
These are finite tests on number fields and polynomials.
The existence proof guarantees termination.
\end{proof}

For the applications \(b_i=p_iq_i\). If \(v\nmid 2b_i r_i\),
the local hypothesis follows already over the residue field.
The equation \(x^2-r_i y^2=b_i\) has \(v-1\) solutions when
\(r_i\) is a square and \(v+1\) otherwise, by the split or
nonsplit norm map. For \(v\ge5\) we may avoid \(x=0\) and then
lift by Hensel's lemma. For \(v=3\) one may first lift a smooth
point and move slightly on the local curve to avoid \(x=0\).
One may repeat Proposition~\ref{prop:sim153} any finite number of
times, adjoining each new normal closure to \(M\) before the
next application. This preserves all the required splitting
conditions and makes the new closures jointly linearly disjoint.
For nonsquare \(r_i\), multiplication of \(x_i+(t-c_i)\sqrt{r_i}\)
by powers of a norm-one Pell unit greater than one gives
infinitely many distinct integral points on the individual conic.

\begin{remark}\label{rem:height153}
The prime \(\ell\) gives an effective height bound. Suppose
\(K_j\) is the compositum through stage \(j\), starting at
\(K_0=\mathbb Q\), and the previous normal closures lie in \(M\).
Write \(D_j:=[K_j:\mathbb Q]\) and \(H_{\rm abs}\) for absolute
multiplicative Weil height. Take
\[
                  \ell>(2j^2)^{D_j(D_j-1)}.
\]
Every \(\alpha\in K_j\setminus K_{j-1}\) generates over
\(\mathbb Q\) a field containing the new factor. Indeed the
fixing subgroup of \(\alpha\) in the product of the symmetric
groups contains the product of the point stabilizers. Its projection
to the last factor contains \(S_{d-1}\). If the projection were
\(S_d\), conjugating the last point stabilizer inside the subgroup
would give the whole last factor, which would put \(\alpha\) in
\(K_{j-1}\). Thus the projection equals \(S_{d-1}\) by maximality,
as claimed.

In particular \(\ell\) ramifies in \(\mathbb Q(\alpha)\). It must
divide the discriminant of the primitive integral minimal polynomial
\(P\) of \(\alpha\), even when \(P\) is nonmonic. Otherwise its
homogenization would have distinct projective roots modulo \(\ell\)
over an algebraic closure. All would lift over an unramified
extension by Hensel's lemma in the two affine charts. For
\(n:=\deg P\), bounding each difference of two roots by twice
the product of their maxima with one gives
\[
 \ell\le|\operatorname{disc}P|
      \le 2^{n(n-1)}H_{\rm abs}(\alpha)^{2n(n-1)}.
\]
Here the leading coefficient contributes its absolute value to
the power \(2n-2\), exactly as in the height formula.
Hence \(H_{\rm abs}(\alpha)>j\). A given integral height bound
therefore reduces the search to a computable finite stage. Within
that stage the degree and height bounds give explicit coefficient
bounds on primitive minimal polynomials by the elementary symmetric
functions of their roots.
\end{remark}

\begin{example}\label{ex:sim153}
Take \(s=1\), \(m=5\), \(b_1=5\cdot7\), \(r_1=17\),
\(c_1=0\), \(\Sigma=\{43\}\) and \(M=\mathbb Q(\sqrt2)\).
The section \(g(T)-X_1\) gives the polynomial
\[
       g(T):=T^5-26T^3+108T+43,\qquad
       P(T):=g(T)^2-17T^2-35.
\]
At the six arguments \(-5,-4,-1,1,4,5\), the values of \(g\)
are \(-372,251,-40,126,-165,458\), respectively.
Their absolute values exceed \(\sqrt{17T^2+35}\) at the
corresponding arguments. Hence each of the five intervening
intervals contains a zero of each of \(g(T)\pm\sqrt{17T^2+35}\).
All ten roots of \(P\) are real and distinct.

The squarefree factor degrees modulo \(79\) and \(31\) are
\((10)\) and \((1,9)\). Modulo \(43\) the roots are
\(\pm1,\pm4,\pm14,\pm16,\pm20\).
Moreover,
\[
       \gcd_{\mathbb F_{23}[T]}(P,P')=T-1,\qquad
       \operatorname{disc}(P)\equiv23\pmod{23^2}.
\]
Thus \(23\) has discriminant exponent one in the root field
and gives an inertia transposition. Together with the two cycle
types this gives \(S_{10}\). Since \(5^2\equiv2\bmod23\),
the normal closure is linearly disjoint from \(M\).
The script \texttt{simcheck153.py} verifies the factor degrees
by computing \(\deg\gcd(P,T^{v^j}-T)\) over \(\mathbb F_v\)
and the discriminant by an integer Sylvester determinant.

For any root \(t\), the pair \((g(t),t)\) is integral in
\(\mathbb Q(t)\) and satisfies \(x^2-17y^2=35\).
Over \(\mathbb Q_5\) and \(\mathbb Q_7\) the left side, when
nonzero, has even valuation since \(17\) is a nonsquare unit.
In the root field the corresponding residue degrees are
\((2,4,4)\) and \((2,8)\), respectively.
\end{example}

\section[Subfields of infinite degree]{Equations over subfields of infinite degree}
\label{sec:hereditary153}

Work inside a fixed effective algebraic closure of \(\Q\).
All subrings contain one. A coefficient map assigns a polynomial
to an input by a terminating algorithm. It need not depend
polynomially on the input. Write \(\mathcal O_L\) for the
integral closure of \(\Z\) in \(L\). We say a field has the
effective Northcott property if we can list all of its elements
of absolute multiplicative Weil height at most \(B\) on input
\(B\in\Z_{>0}\).

\begin{theorem}\label{th:hereditary153}
Given an enumeration of any computably enumerable set
\(W\subseteq\Z_{>0}\), one can construct a totally real
infinite algebraic extension \(K/\Q\) with decidable membership
and computable lists of primes \(p_i,q_i,r_i,a_i,s_i\).
Put \(b_i=p_i q_i\). For every number field \(F\) the field
\(FK\) has the effective Northcott property, uniformly in \(F\).
Let \(L\) be any intermediate field of \(FK/\Q\)
of infinite degree over \(\Q\). For all \(i\) beyond a
computable bound depending only on \(F\), the following hold.
\begin{enumerate}
\item For every \(\mathcal O_{K\cap L}\subseteq R\subseteq L\),
\[
 i\in W\quad\Longleftrightarrow\quad
             x^2-r_i y^2=b_i\quad\text{for some }x,y\in R .
\]
When \(i\in W\) there are infinitely many integral points
already in each sufficiently late factor field contained in \(L\).
The same equivalence holds for the smooth hypersurfaces
\begin{equation}\label{eq:smooth153}
\begin{aligned}
 x^2-r_i y^2&=b_i(1-r_i z^2),\\
 x^2-r_i y^2&=b_i(1+p_i^2 D^2),\qquad
                     D=z^2\ \text{or}\ z^2-r_i w^2 .
\end{aligned}
\end{equation}
\item For every subring \(R\) of \(L\) with fraction field \(L\)
and each choice \(h=z^2-s_i\) or \(h=z^2-a_iw^2-s_i\),
\begin{equation}\label{eq:any153}
 i\in W\quad\Longleftrightarrow\quad
     x^2-r_i y^2=b_i h^2\quad\text{is soluble over }R.
\end{equation}
Every \(L\)-point is smooth, although the hypersurfaces have
geometric singularities. On affirmative inputs the points
over every such \(R\) are Zariski dense.
\end{enumerate}
All the displayed varieties are geometrically integral and
use every indicated variable. For \(F=\Q\) there are no
exceptional indices. These statements also cover every finite
extension of any subfield of \(K\) of infinite degree, by taking \(F\)
generated by the finitely many algebraic generators adjoined.
\end{theorem}

The factor fields are the \(H_j\) constructed below.
Take \(W\) many-one complete. On computably enumerable domains
the corresponding restricted existence problems are computably
enumerable complete, since changing finitely many answers preserves
this property. On arbitrary domains the indicated index sets
still differ from \(W\) by finite sets. We make no general
enumerability assertion for their full Diophantine problems.

\begin{example}\label{ex:order153}
In Example~\ref{ex:sim153} take \(p=5,q=7,r=17,a=43,s=29\).
Then \(29\equiv4\bmod5,\ 29\equiv1\bmod7\), and
\(29^{21}\equiv-1\bmod43\). Thus \(h=8^2-29=35\) gives
\[
              (x,y,z)=(35g(t),35t,8),\qquad
                    x^2-17y^2=35^3
\]
in the smaller order \(\Z+35\mathcal O_{\Q(t)}\).
Taking \(w=0\) gives the other lift in \eqref{eq:any153}.
The unscaled conic has no point in this order. Indeed, for coordinates
\(x=x_0+5u,\ y=y_0+5v\) with rational integers \(x_0,y_0\)
and integral \(u,v\), reduction modulo five first forces
\(5\mid x_0,y_0\). The left side would then belong to
\(25\mathcal O_{\Q(t)}\), whereas \(35\) does not.
\end{example}

\subsection{The primes and the fields}

Enumerate finite Galois extensions \(M_j^0\) of \(\Q\) in
an increasing sequence starting with \(\Q\) and exhausting
\(\overline{\Q}\), by adjoining splitting fields of
successively listed polynomials. Take finite sets
\(W_j\subseteq\{1,\ldots,j\}\) increasing effectively to \(W\).
At step \(j\), let \(M_j\) be the compositum of \(M_j^0\)
and the normal closures of all earlier factor fields.
By Chebotarev choose distinct primes \(p_j,q_j,a_j>3\)
split completely in \(M_j\). Take all five
lists pairwise disjoint without repetitions, avoiding all
previously chosen entries. By the Chinese remainder theorem
and Dirichlet's theorem choose primes satisfying
\begin{equation}\label{eq:label153}
 r_j\equiv1\bmod 8,\quad
 \left(\frac{r_j}{p_j}\right)=\left(\frac{r_j}{q_j}\right)=-1,
 \qquad
 \left(\frac{s_j}{p_j}\right)=\left(\frac{s_j}{q_j}\right)=1,\quad
 \left(\frac{s_j}{a_j}\right)=-1 .
\end{equation}
Take \(r_j,s_j>3\). All these choices are finite searches.

Apply Proposition~\ref{prop:sim153} to the conics with
\(i\in W_j\), with \(M=M_j\), and with
\[
 \Sigma_j=\{a_i:i\le j\}\ \cup\
      \{p_i,q_i:i\le j,\ i\notin W_j\}.
\]
The primes in \(\Sigma_j\) are prime to \(2b_i r_i\) for
each conic on the list, as required. Use \(m=6\), even when
the list is empty. Write \(d_j=6\cdot 2^{|W_j|}\) and
\(D_j=[M_j:\Q]d_j\). Require the auxiliary ramified prime
to satisfy
\[
                   \ell_j>(2j^2)^{D_j(D_j-1)} .
\]
Let \(H_j\) be the field found by the proposition.
Fix one embedding effectively and put
\(K_j=H_1\cdots H_j,\ K_0=\Q,\ K=\bigcup_j K_j\).
All \(H_j\) are totally real. Their normal closures have
groups \(S_{d_j}\) and are jointly linearly disjoint.
The choices use only the finite approximations \(W_j\).

\subsection{Which factors occur in a subfield?}

Choose \(n\) effectively with \(F\subseteq M_n^0\).
For \(F=\Q\) take \(n=1\). At any level \(j\ge n\)
work in the Galois extension with group
\[
   \operatorname{Gal}(M_n/\Q)\times
                   \prod_{n\le k\le j} S_{d_k}
\]
obtained by adjoining to \(M_n\) the indicated normal closures.
The subgroup fixing a subfield of \(FK_j\) contains
each individual point stabilizer \(S_{d_k-1}\) in its
own factor. Its projection there is either the stabilizer
or the full symmetric group. In the latter case conjugating
the stabilizer by elements of the subgroup puts the whole
individual symmetric group in the subgroup. In the former
case the fixed field contains \(H_k\). These statements use
maximality of a point stabilizer and the fact that its
conjugates generate the symmetric group for \(d_k\ge3\).
Removing the individual factors leaves only a subgroup of
the first group. Its fixed field in \(M_n\) lies in
\(FK_{n-1}=M_n\cap FK_j\). Applying this argument to
\(L\cap FK_j\) and taking the union gives
\begin{equation}\label{eq:subfields153}
       L=(L\cap FK_{n-1})\,\prod_{k\in I}H_k,\qquad
       I=\{k\ge n:H_k\subseteq L\}.
\end{equation}
The product denotes the compositum. In particular \(I\)
is infinite. When \(F=\Q\) every subfield of \(K\) is
the compositum of a unique subset of the factors.

Applying the argument to \(\Q(\alpha)\) for
\(\alpha\in FK_j\setminus FK_{j-1}\) with \(j\ge n\)
shows \(H_j\subseteq\Q(\alpha)\).
The discriminant argument of Remark~\ref{rem:height153}
works with upper degree bound \(D_j\), so
\(H_{\rm abs}(\alpha)>j\). The list for height at most
\(B\) is therefore obtained inside \(FK_{\max(n,B)}\).
This gives effective Northcott and decidable membership for
\(FK\) and \(\mathcal O_{FK}\), by taking a computable
upper bound on the height of the element in question.
The tests are uniform in \(F\).

\subsection{The two local obstructions}

If \(i\ge n\) and \(i\notin W\), both \(p_i,q_i\) split
completely in \(F\) and every \(H_j\). They split in the
old fields by choice and in all later ones by \(\Sigma_j\).
In the same way \(a_i\) splits in all of them regardless of
membership. Every finite tuple of elements of \(FK\) may
therefore be viewed in \(\Q_{a_i}\), and for a negative
input also in \(\Q_{p_i}\).

At \(p=p_i\) the valuation of \(x^2-r_i y^2\) is even
whenever this value is nonzero. In fact it equals
\(2\min(v_p(x),v_p(y))\). This excludes \(b_i\) as well as
\(b_i(1-r_i z^2)\). For the last two varieties in
\eqref{eq:smooth153}, the valuation of \(D\), when nonzero,
is even. The terms \(1,p^2D^2\) have distinct even valuations,
so the right side again has odd valuation. Finally at \(a_i\)
the equation \(z^2-a_iw^2=s_i\) is impossible. The two
valuations on the left have different parity for nonzero terms,
forcing both coordinates to be integral and \(s_i\) to be square
modulo \(a_i\). This also excludes \(z^2=s_i\). Thus in
\eqref{eq:any153} we always have \(h\ne0\) and may divide
by \(h^2\).

If \(i\in W\), every sufficiently late factor contains
an integral solution of the binary equation. There are
infinitely many such factors in \(L\) by \eqref{eq:subfields153}.
The other equations in part~(i) admit these solutions with
all extra coordinates zero. Over the algebraic closure,
each equation becomes \(UV=g\) in two of its variables
with \(g\) a nonzero polynomial in the others. This proves
geometric integrality. For \eqref{eq:smooth153}, a singular
point would have \(U=V=0\) and be a critical zero of the
right side, which is impossible by differentiation.
For \eqref{eq:any153} the geometric singular locus is
\(x=y=h=0\) and has no \(L\)-point for \(i\ge n\).
The partial derivatives of each polynomial are linearly
independent over the constants, as seen by their monomials.

It remains to handle a subring that may lack the integral
solutions just constructed. This requires the extra factor
\(h\).

\section[Denominators in arbitrary subrings]{Choosing denominators to reach an arbitrary subring}
\label{sec:orders153}

A given subring can impose different congruences in every
number field. We first move a point on a norm conic so that
all its new denominators occur where \(s_i\) has a square
root. Passage to a second factor cancels the one reciprocity
condition in this construction.

\begin{lemma}\label{lem:ray153}
Let \(A'/A\) be an extension of number fields of even degree,
\(s\in A^\times\), and \(S\) a finite set of places of \(A\)
containing the infinite places and those above two and the
zeros and poles of \(s\). Prescribe \(u_v\in A_v^\times\)
for \(v\in S\). There is a \(u\in (A')^\times\) arbitrarily
close to \(u_v\) at all finite places above \(v\in S\),
simultaneously, with the prescribed signs at real places,
whose fractional ideal away from \(S\) is one prime
\(\mathfrak P\) at which \(s\) is a square. This prime can
avoid any prescribed finite list.
\end{lemma}
\begin{proof}
We use ray class fields as in \cite{CFT153}.
Write \(S'\) for all places over \(S\). First choose
\(u_0\in A^\times\) by weak approximation over \(A\),
to the required finite precisions and with the real signs.
Let \(J_0\) be the part of \((u_0)\) away from \(S\).
Write \(\chi,\chi'\) for the quadratic Artin characters
of adjoining \(\sqrt s\) to \(A,A'\), taking the trivial
character in the split case. Both are unramified outside
the indicated sets. For \(J=J_0\mathcal O_{A'}\),
\[
                \chi'(J)=\chi(J_0)^{[A':A]}=1 .
\]
Indeed at \(w\mid v\) outside \(S\), the Frobenius on the
square root is raised to the residue degree \(f_{w/v}\),
and ideal extension raises the prime to the ramification
index \(e_{w/v}\). Now sum \(e_{w/v}f_{w/v}\) over \(w\mid v\).

Choose a ray modulus supported on \(S'\), containing the
conductor, with the finite exponents sufficiently large for
the desired precision and all real places included.
Chebotarev in the ray class field gives a prime
\(\mathfrak P\) outside \(S'\) in the class of \(J\), avoiding
the given list. It splits in the quadratic algebra, and
\(\mathfrak P J^{-1}=(v_0)\) with \(v_0\) congruent to one at
the finite places of the modulus and positive at the real places.

Take \(u=u_0v_0\). The ray condition preserves the
finite approximations and the real signs.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:hereditary153}]
Fix \(i\in W,\ i\ge n\), and abbreviate \(b=b_i,\ r=r_i,\ s=s_i\).
Choose \(H=H_j\subset L\) containing an integral solution of
\(x^2-r y^2=b\) and another factor \(H_k\subset L\) with \(k>j\).
Put \(H'=HH_k\), \(A=H(\sqrt r)\), \(A'=H'(\sqrt r)\).
There is no quadratic subfield in \(K\) by
\eqref{eq:subfields153} with \(F=\Q\), since every single
factor has degree at least six. In particular both quadratic
extensions are fields and \([A':A]=[H':H]=d_k\) is even.
Write \(\sigma\) for the automorphism changing the sign of
\(\sqrt r\) over \(H'\). The integral point gives
\(\beta\in\mathcal O_A\) of norm \(b\) over \(H\).

There exists an integer \(m\ge1\) such that
\(\Z+m\mathcal O_{H'}\subseteq R\).
Indeed write each element of an integral basis as a fraction
of elements of \(R\). The inverse of each nonzero denominator
is a rational polynomial in that denominator. Clearing the
rational coefficients gives \(m\). We choose \(m\) only after
both factors have been fixed.

For every rational prime \(l\notin\{p_i,q_i\}\) there is
an integral solution \((x_l,y_l)\) over \(\Z_l\) of the
norm equation. At two \(r\) is a square unit and the pair of
factors \(1,b\) gives integral coordinates since \(b\) is odd.
At \(r\), quadratic reciprocity and \eqref{eq:label153}
give \((b/r)=1\), so we may take \(y_r=0\). At all other
such primes use the split algebra or surjectivity of the
unramified norm on units.

Let \(S\) contain all infinite places and precisely the
finite places of \(A\) above the primes dividing \(2mrsb\).
At every place of \(H\) over one of these rational primes
\(l\nmid b\), prescribe a multiplier \(u_v\) in the local
quadratic algebra with
\[
          \beta\,u_v/\sigma(u_v)=x_l+y_l\sqrt r .
\]
This is Hilbert's Theorem 90, also in the split algebra,
since the quotient by \(\beta\) has norm one.
These prescriptions give one component at each corresponding
place of \(A\). At places above \(b\) and at infinity use one.
Apply Lemma~\ref{lem:ray153} and write
\[
     \gamma=\beta u/\sigma(u)=x_0+y_0\sqrt r,\qquad
                              x_0,y_0\in H'.
\]
Use precision high enough that at the specified finite
places over \(l\nmid b\) both coefficients are integral and
agree with \(x_l,y_l\) modulo \(m\). At places over \(b\)
make them integral by closeness to the original point.
The coordinate maps on the quadratic algebra are continuous,
so the precision can also accommodate primes dividing \(2r\).

Away from \(S\), the basis \(1,\sqrt r\) has unit
discriminant. A denominator in either coordinate can occur
only below \(\mathfrak P\) or \(\sigma\mathfrak P\).
If \(\sigma\mathfrak P=\mathfrak P\), the valuations in the
quotient cancel. Otherwise the prime of \(H'\) below
\(\mathfrak P\) splits in \(A'\), so its completion already
contains a square root of \(s\). This last inference uses
the equality of the two completions at a split prime.

Choose \(z\in\mathcal O_{H'}\) by the Chinese remainder theorem.
At each possible denominator prime make \(z^2-s\) sufficiently
divisible to clear the two denominators. Above each rational
\(l\mid b\) prescribe the same rational local square root of \(s\)
at every place over \(l\), to precision making \(z^2-s\) zero
modulo \(m\) there. Such roots exist by \eqref{eq:label153}.
At the other primes of \(m\) take \(z\equiv0\bmod m\).
Then \(z\) agrees modulo \(m\mathcal O_{H'}\) with an ordinary
integer, by the rational Chinese remainder theorem. In four
variables take \(w\) to be any integer multiple of \(m\)
sufficiently divisible at the possible denominator prime.
With either definition of \(h\), the coordinates
\[
                      x=h x_0,\qquad y=h y_0
\]
are integral and agree modulo \(m\) with ordinary integers.
This holds above \(b\) because both residues are zero,
and at the remaining prime powers of \(m\) by the common
rational local approximations. All the coordinates belong
to \(R\), and the norm identity gives \eqref{eq:any153}.

One can multiply \(\gamma\) by all powers of a positive
nontrivial Pell unit of norm one in \(\Z[\sqrt r]\) congruent
to one modulo \(m\). Such a unit is obtained by taking a
power in a finite residue group. The new pairs \(x,y\) are
still in \(R\) and are distinct since \(h\ne0\). For every
admissible choice of \(z\) and, where present, \(w\), they
are dense in the irreducible conic fibre. The choices of
\(z,w\) contain a product of infinite arithmetic progressions.
On \(h\ne0\) division by \(h\) identifies the family with a
product, proving density.
\end{proof}

\section[Uniformity and degree]{Two restrictions on the degree and the number of parameters}
\label{sec:bounds153}

We distinguish the use of one sequence on all subrings from
choosing a sequence for a specified subring. Throughout this
section \(W\) is computably enumerable and many-one complete,
and \(K\) is given by Theorem~\ref{th:hereditary153}.

\begin{theorem}\label{th:bounds153}
For each unital subring \(R\subseteq FK\) with fraction field
of infinite degree over \(\Q\), solubility of single integer
quadratic equations with three unknowns is undecidable.
However, no computable sequence of single equations of degree
at most two, even with varying arity, has index set equal to
\(W\) up to finitely many changes on \emph{every} decidable
subring of \(K\) with fraction field \(K\), including \(K\)
itself.
\end{theorem}

\begin{proof}
If \(R\) is a field use the first equation of
\eqref{eq:smooth153}. Otherwise some rational prime \(l\)
is a nonunit in \(R\), since every algebraic domain containing
\(\Q\) is a field. Use
\begin{equation}\label{eq:nonunit153}
      (1+lX)^2-r_iY^2-b_iZ^2=0.
\end{equation}
For all large negative instances the form in three homogeneous
coordinates is anisotropic over \(\Q_{p_i}\), by the valuation
argument above. Also \(1+lX\ne0\) in \(R\).

On a positive instance choose a late \(H_j\) in the fraction
field as above and \(m\ge1\) with \(\Z+m\mathcal O_{H_j}\subset R\).
The conic \(1-r_i u^2-b_i v^2=0\) has an \(H_j\)-point by
division by the first coordinate of the binary solution.
That coordinate cannot vanish because the field is totally real.
We need a rational integral local point at \(l\) to impose
the conductor condition. Choose an index cutoff past the
possible occurrence of \(l\) as \(p_i,q_i\) or \(r_i\).
At two take \(u=1/\sqrt{r_i},v=0\). At any other such prime
the nonsingular binary form represents one over the residue
field, and the point lifts. Use weak approximation on the
rational conic over \(H_j\) to take \(u,v\) arbitrarily close
to this same pair at every place above \(l\). In particular
they are integral there and congruent to common rational
integers modulo \(lm\) there. Choose a positive integer
\(c\equiv1\bmod l^{1+v_l(m)}\) clearing their other denominators
and divisible enough that \(cu,cv\) are multiples of \(m\)
at all places over primes dividing \(m\) other than \(l\).
The rational Chinese remainder theorem gives
\(cu,cv\in\Z+m\mathcal O_{H_j}\). Now put
\((X,Y,Z)=((c-1)/l,cu,cv)\). This proves the first assertion.
The vertex of this affine cone is excluded on the specified ring.

For the second assertion suppose a computable sequence \(G_i\)
works on \(K\). Put \(K_0=\Q\) and use the finite layers \(K_j\)
above. For each \(j\), solubility of \(G_i\) over \(K_j\)
is decidable by linear algebra and Hasse--Minkowski.
Thus infinitely many \(i\in W\) have points in \(K\) but
none in \(K_j\), since otherwise \(W\) would differ only
finitely from a decidable set. Choose an increasing sequence
of such \(i_j\) effectively by searching the enumeration of
\(W\) and points of \(K\) in parallel.

Every real embedding of \(K_j\) extends to one of the totally
real fields carrying the given point. Hence \(G_{i_j}\)
has no point at some finite place of \(K_j\).
For clarity, the local principle for affine quadratics
follows by diagonalizing the quadratic part. A nonzero
linear term on its radical gives a point. Otherwise complete
squares in the nondegenerate part. Zero target gives a point,
and for nonzero target isotropy of the homogenization
gives a point with last coordinate nonzero, either directly
or because an isotropic nondegenerate form represents every
scalar. Constant equations are immediate.

By compactness we can find a rational integer \(m_j\ge2\)
such that \(G_{i_j}\) has no zero modulo
\(m_j\mathcal O_{K_j}\), by searching finite quotients.
Put \(c_0=1,\ c_{j+1}=m_j c_j\) and
\[
               R_*=\sum_{j\ge0} c_j\mathcal O_{K_j}
\]
using finite sums. The summands are closed under products
into the summand of larger index, and the fraction field is
\(K\). Moreover
\[
       R_*\cap K_j=\sum_{k=0}^j c_k\mathcal O_{K_k}.
\]
Indeed the tail is in \(c_{j+1}\mathcal O_K\), whose intersection
with \(K_j\) is \(c_{j+1}\mathcal O_{K_j}\).
Membership is decidable by finding a layer after testing membership
in \(K\), then doing integer linear algebra there.
Every tuple from \(R_*\) reduces modulo \(m_j\mathcal O_K\) to a
tuple from \(\mathcal O_{K_j}\). Since
\(m_j\mathcal O_K\cap K_j=m_j\mathcal O_{K_j}\), this excludes
\(G_{i_j}\) for every \(j\). The infinitely many discrepancies
prove the assertion.
\end{proof}

\begin{proposition}\label{prop:tsen153}
Two integer coefficient parameters suffice for the binary
conics on all the fields \(L\) of Theorem~\ref{th:hereditary153},
up to the stated finite exceptions. A single integer parameter
entering polynomially into a generically smooth plane conic
with a fixed affine chart cannot do this, even if its values
are supplied by an arbitrary computable preprocessing of \(i\).
\end{proposition}
\begin{proof}
Use \(r_i,b_i\) for the upper bound. For the lower bound,
Tsen's theorem \cite{Tsen153} gives a point over
\(\overline{\Q}(t)\). A smooth conic with a point is rational,
so one can take an affine point. The coefficients of its two
rational functions belong to one number field \(F\).
For all but finitely many integer parameters it specializes
to an \(F\)-point. Thus over \(FK\) the parameter set is
cofinite and its inverse image by any computable map is
decidable, contrary to the required property.
\end{proof}

\section[One and two variables]{One variable and two variables inside the same field}
\label{sec:jumps153}

Write \(\mathcal U(R)\) for the set of univariate integer
polynomials with a root in \(R\), and \(\mathcal D_m(R)\)
for the analogous set in at most \(m\) variables.
Let \(A\) be a set of positive integers and let \(A'\) be the
set of indices \(i\) of oracle programs halting on input \(i\)
with oracle \(A\), in a standard numbering with padding.
A truth table uses finitely many queries chosen computably
from the input before any answers are given. A one-one
reduction uses a computable injection without an oracle.

\begin{theorem}\label{th:jumps153}
One can choose a single \(K\) satisfying
Theorems~\ref{th:hereditary153} and~\ref{th:bounds153}
for a fixed computably enumerable complete \(W\)
with the following additional property. For each \(A\) there
is a subfield \(L_A\subset K\) of infinite degree such that,
for every number field \(F\), writing \(E=FL_A\), we have
\[
 \deg_T\mathcal U(E)=\deg_T\mathcal U(\mathcal O_E)=\deg_T A,
 \quad
 \deg_T\mathcal D_m(E)=\deg_T\mathcal D_m(\mathcal O_E)
                   =\deg_T A'\quad(m\ge2).
\]
Each univariate problem is one-one complete for the sets
truth-table reducible to \(A\), already on monic irreducible
polynomials. Each problem with \(m\ge2\) is one-one complete
for the sets computably enumerable in \(A\), already on binary
conics. The latter completeness holds also on the smooth
quartics in exactly three or four variables of the form
in \eqref{eq:smooth153} with a second list of primes.

On every subring \(R\) with fraction field \(E\) the second
list in \eqref{eq:any153} has the same completeness property,
and \(A\le_T\mathcal U(R)\). If \(R\) is computably enumerable
in \(A\), its unrestricted problem in any fixed number of
variables at least three has degree \(\deg_T A'\).
\end{theorem}

\begin{proof}
At step \(j\) also choose five fresh primes
\(\widehat p_j,\widehat q_j,\widehat r_j,\widehat a_j,\widehat s_j\)
by the same rules with the same \(M_j\), keeping all ten lists
disjoint. Write \(\widehat b_i=\widehat p_i\widehat q_i\).
Partition the stages into two kinds \(D(n,t)\) and \(B(i,t)\),
with all indices positive. Use the odd and even stages
respectively, listing pairs in order of increasing sum within
each kind. Each stage number is at least each of its indices.

At a stage \(B(i,t)\) append just the conic
\(x^2-\widehat r_i y^2=\widehat b_i\) to the original list
for \(W_j\). At a stage of type \(D\) append nothing.
In both cases include in \(\Sigma_j\) every \(\widehat a_k\)
with \(k\le j\), and both \(\widehat p_k,\widehat q_k\)
for each \(k\le j\) whose second conic was not appended.
Use the new list length in \(d_j\) and the bound for
\(\ell_j\). Proposition~\ref{prop:sim153} applies unchanged.
All the original conditions are preserved, and every \(d_j\)
is still even and at least six. No oracle has been used.

Now form \(L_A\) from exactly the factors \(H_j\) at these stages:
\begin{itemize}
\item all \(D(1,t)\), and \(D(n+1,t)\) whenever \(n\in A\),
\item \(B(i,t)\) whenever program \(i\) with oracle \(A\)
halts on input \(i\) within \(t\) steps.
\end{itemize}
Write \(I_A\) for this index set. It is truth-table reducible
to \(A\), since one can simulate the finite computation tree
with both answers at every oracle query. Put \(N=n(F)\)
as in Section~\ref{sec:hereditary153}. For \(j\ge N\),
\[
 E\cap FK_j=F\prod_{\substack{k\le j\\ k\in I_A}}H_k .
\]
Indeed the normal closures of any finite collection of later
factors are jointly disjoint from the normal closure of
\(FK_j\) by construction. Intersect the compositum with
\(FK_j\) first for a finite collection and then take the union.

For a nonzero input polynomial compute all algebraic roots
and a common integral height bound \(B_0\), discarding
nonintegral roots for the integer ring. All possible roots
in \(E\) lie in \(FK_j\) with \(j=\max(N,B_0)\) by the
height bound. Test membership in the displayed finite field
for every possible answer pattern through stage \(j\).
This is a truth table. The zero polynomial is immediate.

Conversely let \(V\) be truth-table reducible to \(A\).
From input \(x\) compute a program \(i\) that ignores its
input, evaluates this particular table, and halts exactly
on a positive answer. Compute a time \(t\ge N\) sufficient
for all positive branches, using the finite table and the
explicit evaluation routine. The monic defining polynomial
of \(H_{B(i,t)}\) has an integral root in \(E\) if \(x\in V\).
Otherwise its splitting field is disjoint from \(E\).
Indeed the omitted normal closure is disjoint from the
compositum of \(F\) and the earlier closures, and all later
closures are jointly disjoint from that compositum enlarged
by the omitted closure. This excludes every conjugate root.
The program indices can be made distinct for distinct inputs
by padding, and the defining polynomials are then distinct
by disjointness. This proves the one-one lower bound. Applying the same test
to \(A\) and its complement gives a pair of algebraic
integers of which precisely one has a conjugate in \(E\).
For any such conjugate in \(\operatorname{Frac}(R)\) a
positive integer multiple belongs to \(R\), by clearing the
rational coefficients in the inverse of a denominator.
For each test \(f\) of degree \(d\), query
\(\mathcal U(R)\) on \(c^df(T/c)\) for \(c=1,2,\ldots\)
in parallel. Exactly one search succeeds. This proves
\(A\le_T\mathcal U(R)\).

For \(i\ge N\) with \(i\notin A'\) all selected factors and
\(F\) split completely at \(\widehat p_i\). This follows from
the choice of that prime for stages before \(i\), and from
the enlarged splitting sets and the omission of every
\(B(i,t)\) thereafter. The same holds at \(\widehat a_i\)
regardless of the answer. Thus the two local obstructions
apply. For \(i\in A'\) all sufficiently late \(B(i,t)\)
are selected. Each supplies an integral point, and we can
choose a further selected factor of even degree for the
argument of Section~\ref{sec:orders153}. This proves the
asserted equivalences with \(A'\) above the cutoff. Padding
the oracle program to an index at least \(N\), while keeping
its original input fixed in the code, removes the cutoff
from the reductions. In reducing any set computably enumerable
in \(A\), choose the padded indices injectively. The primes
in the second list are distinct, so the resulting equations
are distinct. The restricted index sets are computably
enumerable in \(A\) since they differ from \(A'\) only on
a finite set. The full upper bounds follow by enumerating
tuples when the domain is computably enumerable in \(A\),
as it is for \(E\) and \(\mathcal O_E\) by the finite
membership test above.
\end{proof}

\begin{corollary}\label{cor:localize153}
If \(A\le_T C\) and \(C\) is computably enumerable in \(A\),
there is a localization \(R\) of \(\mathcal O_E\) with
\[
      \deg_T\mathcal U(R)=\deg_T C,\qquad
      \deg_T\mathcal D_m(R)=\deg_T A' \quad(m\ge2).
\]
The monic univariate problem still has degree \(\deg_T A\).
\end{corollary}
\begin{proof}
Invert exactly the rational primes \(l_n\) with \(n\in C\),
where \(l_n\) denotes the \(n\)-th prime. The resulting
ring is computably enumerable in \(A\). The equation
\(l_n X=1\) detects \(n\in C\), since no product of the other
primes times \(1/l_n\) is integral.
For the converse, test each algebraic root for membership
in \(E\) with oracle \(A\), then test whether all primes
in the denominators of the coefficients of its monic minimal
polynomial are inverted. This is necessary by integrality
over the localized rational integers, and sufficient by
clearing a power of those primes in the element. Monic
integer polynomials need no denominator tests. Finally
the binary conic reductions persist between
\(\mathcal O_E\) and \(E\).
\end{proof}

\section[Degrees between the bounds]{Degrees between the univariate problem and its jump}
\label{sec:spectrum153}

Fix the very same field \(K\) as in Theorem~\ref{th:jumps153}.
For a set \(I\) of stage numbers write \(L(I)=\prod_{j\in I}H_j\).
All the following degree calculations hold for every number
field \(F\), for both \(R=FL(I)\) and \(R=\mathcal O_{FL(I)}\).
Write \(\mathcal D(R)=\bigcup_{m\ge1}\mathcal D_m(R)\)
using a common coding of polynomials.

\begin{theorem}\label{th:spectrum153}
For every infinite \(I\), if \(\mathbf a=\deg_T I\), then
\[
 \deg_T\mathcal U(R)=\mathbf a,\qquad
 \mathbf a\vee\mathbf 0'\ \le\ \deg_T\mathcal D_2(R)\
 \le\ \deg_T\mathcal D(R)\ \le\ \mathbf a' .
\]
Each Diophantine degree here is computably enumerable in
\(\mathbf a\). For every \(\mathbf a\), both endpoints are
attained with \(\deg_T\mathcal D_2(R)=\deg_T\mathcal D(R)\).
Moreover, if \(\mathbf a\) is computably enumerable or
\(\mathbf a\ge\mathbf0'\), every degree \(\mathbf b\)
computably enumerable in \(\mathbf a\) and above or equal to
\(\mathbf a\vee\mathbf0'\) is attained with both degrees equal
to \(\mathbf b\). In all these realizations \(I\) is independent
of \(F\). In each realization the common degree is already
attained by the index set of the second list of binary conics,
and separately by each second list of three- and four-variable
quartics in \eqref{eq:smooth153}. It is also attained by each
list in \eqref{eq:any153} on every unital subring of fraction
field \(FL(I)\).
\end{theorem}

\begin{proof}
For the univariate upper bound use the finite intersection and
height argument above with oracle \(I\). For the lower bound
the defining polynomial of \(H_j\), for \(j\ge n(F)\), detects
\(j\in I\) by disjointness. The finitely many earlier bits
can be hardcoded. The primary conics give the lower bound
\(\mathbf0'\). Every solution has its coordinates in a finite
compositum. In particular any solubility question is of the form
\begin{equation}\label{eq:positivequery153}
                 (\exists J\in\mathcal W_e)\ J\subseteq I ,
\end{equation}
where \((\mathcal W_e)_{e\ge1}\) lists all computably enumerable
families of finite subsets of the positive integers. To obtain
the index, enumerate finite sets \(J\) for which a solution is
found by search in \(F L(J)\) or its ring of integers.
This proves the general bounds. For the assertions about the second lists, observe that
outside the finite prefix each of their index sets is
\[
                 T(I)=\{i:\exists t,\ B(i,t)\in I\}.
\]
Indeed a nonempty column gives an integral point in a selected
factor, and a later selected factor supplies the even extension
for the subring argument. An empty column gives complete
splitting at the obstructing prime. Thus it will suffice to
check the degree of \(T(I)\) in each realization. The upper
endpoint is Theorem~\ref{th:jumps153}.

\paragraph{The lower endpoint.}
For \(\mathbf a=\mathbf0\) use Theorem~\ref{th:jumps153}
with the empty oracle. Otherwise take
a real \(\alpha\in(0,1)\) of degree \(\mathbf a\) which is
not right computably enumerable, that is, not the limit of a
computable decreasing sequence of rationals. For a noncomputable
computably enumerable degree, encode the characteristic function
of a computably enumerable representative in ternary digits
zero and two. This gives a left computably enumerable irrational
which cannot also be right computably enumerable. For any other
nonzero degree a real of that degree cannot be right computably
enumerable, since its upper cut would give a computably enumerable
representative.

List the rationals \(q_n\in(0,1)\) effectively. Include all
\(D(1,t)\) and just those \(D(n+1,t)\) with \(q_n<\alpha\).
Include \(B(2n,t)\) by that same test \(q_n<\alpha\).
Include \(B(2n-1,t)\) exactly if \(n\in W_t\).
This set \(I\) has degree \(\mathbf a\), while \(T(I)\)
has degree \(\mathbf a\vee\mathbf0'\).
Discard sets \(J\) involving an excluded odd column position.
For each remaining \(J\) let \(r(J)\) be the maximum of zero
and the finitely many \(q_n\) that its \(D\) and even \(B\) positions require. Then
\eqref{eq:positivequery153} is true exactly when
\[
       \alpha>\inf\bigl(\{1\}\cup
          \{r(J):J\in\mathcal W_e\text{ remaining}\}\bigr).
\]
The right side is right computably enumerable, uniformly in \(e\),
so \(\mathbf0'\) computes approximations to it by bisection
using strict upper bounds. Equality is impossible. Comparing
the two reals thus terminates with oracle
\(\mathbf a\vee\mathbf0'\). The argument works also if the
discard rule on \(J\) is replaced by any computable condition
on its odd column positions. In that case the comparison decides
whether some \(J\) meets the condition and has all its required
\(D\) and even column positions present.

\paragraph{Computably enumerable base degree.}
Assume \(\mathbf a\ne\mathbf0\) is computably enumerable and
choose a computably enumerable \(A\) of degree \(\mathbf a\).
By restricted jump inversion in the form proved by Cooper,
Li and Xia~\cite{CLX153} there is a computably enumerable
\(X\) of degree below \(\mathbf a\) with \(\deg_T X'=\mathbf b\).
In the selection rule in Theorem~\ref{th:jumps153} retain \(A\)
at stages \(D\) but use \(X\) as the oracle at stages \(B\).
The resulting \(I\) has degree \(\mathbf a\) by the \(D\)
stages and the bounded simulations. It is computably enumerable
in \(X\), since the positive \(D\) stages are already computably
enumerable. Hence \eqref{eq:positivequery153} is decidable in
\(X'\). The second conics detect \(X'\) up to finitely many
indices, giving the reverse inequality.

\paragraph{Base degree computing the halting problem.}
Suppose now \(\mathbf a\ge\mathbf0'\). Choose \(\alpha\)
as above and use exactly the same stages of type \(D\) as at
the lower endpoint, including also the same even columns. Let \(A\) be its lower cut, and
let \(V\) have degree \(\mathbf b\) with an increasing finite
enumeration \(V_s\) relative to \(A\). We now select the odd column positions
\(B(i,t)\) using \(A\) so that all queries
\eqref{eq:positivequery153} are decidable in \(V\), while
nonemptiness of suitable columns \(\{B(i,t):t\ge1\}\) recovers
\(V\) from \(\mathcal D_2(R)\).

Order the requirements as \(P_1,C_1,P_2,C_2,\ldots\).
Here \(P_e\) records an answer to \eqref{eq:positivequery153}
and \(C_e\) reserves a column to code \(e\in V\).
Keep a growing finite binary string for membership of the
odd column positions in stage order. Its bits never change. Records
for the requirements, in contrast, may be cancelled.
An empty reserved column is protected until its record is
cancelled or its index enters \(V_s\).

At round \(s\), if any currently protected \(C_k\) has
\(k\in V_s\), take the least such \(k\). Place a one at a fresh
position of its column, release its protection and cancel all
records after \(C_k\). Whenever extending the string, fill
unspecified intervening bits with zeros. Now initialize missing
records through \(C_s\) in priority order as follows.
\begin{enumerate}
\item For \(P_e\), ask whether some \(J\in\mathcal W_e\)
has its required \(D\) and even column positions present,
its required odd column positions compatible with the string, and none of the latter
in a protected column. The last two conditions are computable
with the current finite data. The comparison at the lower
endpoint decides this question with oracle \(A\), since
\(\mathbf a\ge\mathbf0'\). On a positive answer find such
a \(J\) by search and extend the string to include all
its required ones. Record the answer in either case.
\item For \(C_e\), choose a previously unused odd column of index
at least \(e\) beyond all column numbers in the string and
all earlier choices. If \(e\in V_s\), put a one in that
column immediately. Otherwise protect it.
\end{enumerate}
End the round by appending a zero. This defines \(I\le_T A\)
and the \(D\) stages give the reverse reduction.

A record for \(P_e\) or the column choice of \(C_e\) can be
cancelled only by an entry into \(V_s\) of an index \(k<e\).
Thus after round \(e\) and all such entries, their records
are permanent. A final positive answer has a permanent
witness. A final negative answer is correct since all protected
columns considered at that initialization stay empty, and
the final string extends the string then tested. With oracle
\(V\) we can compute \(A\), find a round by which all members
of \(V\) less than \(e\) have appeared, and simulate through
that round or round \(e\), whichever is later. This gives the
final answer to \(P_e\). Consequently \(\mathcal D(R)\le_T V\).

Conversely \(T(I)\) computes \(A\) by its even columns. Given the already recovered bits of \(V\) below
\(e\), the same simulation gives the final column of \(C_e\).
It contains a one precisely when \(e\in V\), a question
decided by \(T(I)\). This completes the induction and gives
\(V\le_T T(I)\). Since membership in \(T(I)\) is itself a
positive query, the degrees agree.
\end{proof}
\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.

\begingroup\small
\begin{thebibliography}{99}
\bibitem{DPR} M. Davis, H. Putnam and J. Robinson.
\href{https://doi.org/10.2307/1970289}{The decision problem for exponential Diophantine equations}.
\emph{Ann. of Math.} (2) \textbf{74} (1961), 425--436.
\bibitem{Mat} Yu. V. Matiyasevich.
\href{https://doi.org/10.1070/IM1971v005n01ABEH001004}{Diophantine representation of enumerable predicates}.
\emph{Math. USSR-Izv.} \textbf{5} (1971), 1--28.
\bibitem{SX} Z.-W. Sun and J. Xie.
\href{https://hexagonmath.org/pdf/2612.00568v1}{On Hilbert's tenth problem with 4 or 5 unknowns}.
Hexagon preprint 2612.00568v1, 6 December 2026.
\bibitem{Shlap153}
A. Shlapentokh.
\href{https://arxiv.org/abs/0705.4324}{Rings of algebraic numbers in infinite extensions of \(\Q\) and elliptic curves retaining their rank}.
arXiv:0705.4324.

\bibitem{Conrad153}
B. Conrad.
\href{https://math.stanford.edu/~conrad/vigregroup/vigre05/mb.pdf}{Overview of Moret-Bailly's theorem on global points}.
Expository notes.

\bibitem{Kadets153}
B. Kadets.
\href{https://arxiv.org/abs/2207.13637}{Galois specialization to symmetric points and the inverse Galois problem up to \(S_n\)}.
arXiv:2207.13637.

\bibitem{SerreSim153}
J.-P. Serre, \emph{Topics in Galois Theory}, second edition,
Research Notes in Mathematics \textbf{1}, A K Peters,
Wellesley, MA, 2008.

\bibitem{CFT153}
J. S. Milne.
\href{https://www.jmilne.org/math/CourseNotes/cft.html}{Class field theory}.
Course notes, version 4.03, Chapters V and VII.

\bibitem{Tsen153}
The Stacks Project Authors.
\href{https://stacks.math.columbia.edu/tag/03RD}{Tsen's theorem}.
The Stacks Project, Tag 03RD.

\bibitem{Ganz153}
D. Ganz.
\href{https://hexagonmath.org/pdf/2612.00860v1}{The decidability frontier of Diophantine problems}.
Hexagon preprint 2612.00860v1, December 2026.

\bibitem{CLX153}
S.~B. Cooper, A. Li and M. Xia.
\href{https://doi.org/10.3233/COM-180083}{Splitting and jump inversion in the Turing degrees}.
Computability \textbf{7} (2018), nos.~2--3.

\end{thebibliography}
\endgroup
\end{document}